\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor,fvextra}
\usepackage[hidelinks]{hyperref}
\usepackage{embedfile}
\newif\ifwritedata
\newcommand{\inputfile}[1]{\IfFileExists{./#1}{\writedatafalse}{\writedatatrue}}
\newcommand{\codefont}{\fontsize{8.3}{10.1}\selectfont}

\newcommand{\source}[3]{%
  \VerbatimInput[fontsize=\codefont,numbers=left,numbersep=6pt,
     xleftmargin=17pt,firstline=#2,lastline=#3,firstnumber=#2,
     stepnumber=5,frame=lines,framerule=0.25pt,framesep=3pt]{#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Law}{\mathcal L}
\newcommand{\ind}{\mathbf 1}
\newcommand{\La}{\Lambda}
\newcommand{\del}{\Delta}
\newcommand{\diag}{\operatorname{diag}}
\title[A two-fifths bound for union-closed families]
{A two-fifths bound for union-closed families}

\author{Yaoran Yang}
\address{School of Mathematics, Sichuan University, Chengdu, China}

\author{Yutong Zhang}
\address{School of Mathematics, Sichuan University, Chengdu, China}

\date{December 2026}
\hypersetup{pdftitle={A two-fifths bound for union-closed families}}
\inputfile{check.py}
\ifwritedata

\fi
\embedfile[mimetype={text/x-python},filespec={check.py},desc={Rational verification program}]{check.py}
\inputfile{generate.py}
\ifwritedata

\fi
\embedfile[mimetype={text/x-python},filespec={generate.py},desc={Certificate generator}]{generate.py}
\inputfile{audit.py}
\ifwritedata

\fi
\embedfile[mimetype={text/x-python},filespec={audit.py},desc={Ball arithmetic cross-check}]{audit.py}
\inputfile{requirements.txt}
\ifwritedata

\fi
\embedfile[mimetype={text/plain},filespec={requirements.txt},desc={Packages for optional programs}]{requirements.txt}
\inputfile{verify.log}
\ifwritedata

\fi
\embedfile[mimetype={text/plain},filespec={verify.log},desc={Output of the exact verifier}]{verify.log}
\inputfile{audit.log}
\ifwritedata

\fi
\embedfile[mimetype={text/plain},filespec={audit.log},desc={Output of the ball check}]{audit.log}
\begin{document}
\begin{abstract}
We prove that a finite union-closed family of finite sets with
nonempty union has an element in more than two fifths of its members.
We condition two independent random sets on their union and a binary
label at each occupied coordinate. Two independent draws from this
conditional law give four new unions. A convexity argument reduces
the main entropy estimate to one supporting plane per pair of
parameters. The proof is computer-assisted. We give the complete
verification and search programs, together with the finite certificate.
The verifier uses only integer and rational arithmetic.
\end{abstract}
\maketitle

\section{The theorem and the sampling argument}\label{experiment}

A family $\F$ is union-closed if $A\cup B\in\F$ whenever $A,B\in\F$.
Frankl conjectured that some element belongs to at least half the
members whenever the union is nonempty. We prove the following bound.

\begin{theorem}\label{thm}
If $\F$ is a finite union-closed family of finite sets and
$\bigcup\F\ne\varnothing$, then some $i$ satisfies
\[
         5\bigl|\{A\in\F:i\in A\}\bigr|>2|\F|.
\]
\end{theorem}

Gilmer \cite{G} compared the entropy of a uniform member with that
of the union of two independent members. Sawin \cite{S} and Liu \cite{L} studied
other couplings. Yang and Zhang \cite{Y} used pairs resampled from a
common record, including some counts of occurrences, in their proof
of a $0.3888$ bound. We use a binary label with probabilities depending
on the two histories. The coefficient $3$ below makes it possible to
eliminate one probability from the local calculation by convexity.

\subsection*{The five unions}
Let $X$ be a random subset of $[n]$, let $Y$ be an independent copy,
and write $Z=X\cup Y$. Generate a word $G$ of labels as described
below. Given $(Z,G)$ draw two independent ordered pairs
\[
  (A_1,A_2),\ (B_1,B_2)
       \quad\text{with law }\Law((X,Y)\mid Z,G).
\]
Both pairs have union $Z$. Write $U_{ij}=A_i\cup B_j$ for
$i,j\in\{1,2\}$. We will prove that if $H(X)>0$ and each element
is absent from $X$ with probability at least $3/5$, then the labels
can be chosen so that
\begin{equation}\label{goal}
             \sum_{i,j=1}^2 H(U_{ij})+3H(Z)>7H(X).
\end{equation}
To deduce Theorem~\ref{thm}, take $X$ uniform on $\F$.
Identify the ground set with $[n]$. All five unions
belong to $\F$, so each entropy on the left is at
most $\log|\F|=H(X)$. This contradicts \eqref{goal} if $|\F|>1$
and all frequencies are at most $2/5$. A one-member family with
nonempty union has an element of frequency one.

\subsection*{Structure of the proof}
Section~\ref{sec:local} bounds the entropy difference from below
by a sum over coordinates. Section~\ref{sec:plane} proves the convexity
lemma for the probability vectors in these bounds. We handle small
conditional entropy in Section~\ref{sec:small}. The two finite tests
in Section~\ref{sec:tests} cover the rest. Only
Proposition~\ref{comp} requires computation.

The complete verifier is printed in Appendix~\ref{app:check}.
Appendix~\ref{app:gen} gives the program that generates the rational
certificate. Appendix~\ref{app:cross} checks the same inequalities
with interval enclosures for the logarithms. The programs and data
are embedded in both the \LaTeX{} source and the PDF. Section~\ref{run}
gives the commands to reproduce the calculation.

\section{The local inequality}\label{sec:local}

Use natural logarithms, Shannon entropy $H$, relative entropy $D$,
and $h(x)=-x\log x-(1-x)\log(1-x)$, with $0\log0=0$.
For a probability vector $p$, we use
\[
 H(p)=-\sum_i p_i\log p_i,\qquad
 D(p\Vert q)=\sum_{i:p_i>0}p_i\log\frac{p_i}{q_i}.
\]
The latter is infinite if a denominator vanishes on the support
of $p$. All random variables in the experiment take finitely many
values.

\subsection*{Conditional probabilities}
Read the coordinates in order, writing $1$ for absence. Fix a
coordinate $k$ and set
\[
 Q=\Prob(k\notin X\mid X_{<k}),\qquad
 m=\E Q,\qquad e=\E h(Q).
\]
The earlier bits are denoted by $X_{<k}$. Let $x,y$ be the two
conditional probabilities for $(X,Y)$. They are independent copies
of $Q$ before any conditioning on the union. Put $J=\ind_{\{k\in Z\}}$. Given these
two histories, both omission bits are $1$ with probability $xy$.
In that case $J=0$. The three remaining states have masses
\[
  \begin{array}{c|ccc}
      \text{state }d &1&2&3\\ \hline
      \text{bits}&(1,0)&(0,1)&(0,0)\\
      P_d&x(1-y)&(1-x)y&(1-x)(1-y)
  \end{array}
\]

\subsection*{A label rule}
Each pair history specifies two probability vectors $R_0,R_1$ on
the three states. Put $\lambda_0=4/5,\ \lambda_1=1/5$ and
$R=\sum_g\lambda_g R_g$. Require $R_d>0$ whenever $P_d>0$.
For $J=0$ give the coordinate a dummy label. In state $d$ take
\[
       \Prob(G_k=g\mid X,Y)=\lambda_g R_g(d)/R_d .
\]
This specifies probabilities summing to one. The vector $R$ is a
reference distribution and may differ from $P/(1-xy)$. When they
agree, the label has law $\lambda$ given the two histories and
$J=1$, and the conditional state law given the label $g$ is $R_g$.

Generate the labels independently given the two sets. After
resampling, the two pairs share the \emph{same} label word. Use
superscripts $A,B$ to evaluate the rule at their respective histories. Define a probability vector
$\rho$ on five classes by
\[
 \rho_{ij}=\sum_g\lambda_g R_g^A(i)R_g^B(j)\quad (i,j\le2),
 \qquad \rho_5=1-\sum_{i,j\le2}\rho_{ij}.
\]
Number the first four classes in row order. The fifth collects all
cases with at least one state equal to $3$.
In particular $\rho$ need not be the actual conditional distribution
of these classes.

\subsection*{A one-coordinate example}
Take $n=1$ and let the probability of absence be $3/5$. Conditional on
$J=1$, the probabilities of states $1,2,3$ are $3/8,3/8,1/4$.
Keeping the union alone gives
\[
 \Prob(1\notin U_{11})=\frac9{25}+\frac{16}{25}\left(\frac38\right)^2
                     =\frac9{20}.
\]
Now take $R_g=(s_g/2,s_g/2,1-s_g)$ with $s_0=11/12,\ s_1=1/12$.
The mixture $R$ is the same conditional state law. The probability
of absence becomes
\[
 \frac9{25}+\frac{16}{25}\left[
       \frac45\left(\frac{11}{24}\right)^2+
       \frac15\left(\frac{1}{24}\right)^2\right]=\frac{421}{900}.
\]
This probability is closer to $1/2$, so the entropy is larger.
On several coordinates we must also account for the information
revealed by conditioning on the entire word $(Z,G)$.

\subsection*{An entropy calculation}
At coordinate $k$ condition on all earlier bits of the four sets
and of $G$. We call this the full past. Let $z$ be the
conditional probability of $J=0$ and let $q$ be the conditional law
of the five classes given also $J=1$. Write
\[
 t=\frac z{1-z},\qquad
 \La(a,b)=(a+b)\log(a+b)-a\log a-b\log b,
\]
\[
 W(t,q)=\La(t,1)+\sum_{i=1}^4\bigl(h(q_i)-\La(t,q_i)\bigr).
\]
Terms multiplied by $J$ are taken as zero when $z=1$.

\begin{lemma}\label{local}
The left side of \eqref{goal} minus its right side is at least
$\sum_k\del_k$, where the term for the current coordinate is
\begin{equation}\label{score}
 \del_k=5e+6\E\sum_{d=1}^3 P_d\log R_d+
                  \E\!\left[J\bigl(W(t,q)+3D(q\Vert\rho)\bigr)\right].
\end{equation}
For any vector $v$ determined by a pair history,
\begin{equation}\label{psd}
 \E J\langle v^A,v^B\rangle
 =\E J\|\E(v^A\mid Z,G)\|^2\ge0 .
\end{equation}
\end{lemma}

\begin{proof}
Conditional on $(Z,G)$ the vectors in \eqref{psd}
are independent and identically distributed, and $J$ is known.
This proves \eqref{psd}. Each pair together with $G$ has the
original joint law of $(X,Y,G)$. Write $D_*=(A_1,A_2,B_1,B_2)$.
Since $Z$ is determined by either pair, the chain rule gives
\begin{align}
 H(D_*,G)&=H(Z,G)+2H(X,Y\mid Z,G)\notag\\
         &=2H(X,Y,G)-H(Z,G)\notag\\
         &=4H(X)+2H(G\mid X,Y)-H(Z)-H(G\mid Z).
                                                          \label{joint}
\end{align}

For the four output bits, absence occurs on the dummy outcome and
in their respective classes. Conditioning on the full past thus
gives the sum of entropies
\[
 \sum_{i=1}^4 h\bigl(z+(1-z)q_i\bigr)=3h(z)+(1-z)W(t,q).
\]
Here we used $(1+t)h((t+x)/(1+t))=\La(t,1)+h(x)-\La(t,x)$.
Conditioning each output on its own past can only increase the sum
after averaging, since its earlier bits are functions of the full past.
Let $\nu$ denote the conditional law of
the two states and the label given the full past and $J=1$.
The corresponding summand of $H(D_*,G)$ is $h(z)+(1-z)H(\nu)$.
Substitution of \eqref{joint} cancels the terms $3h(z)$.
With $\mathcal D$ denoting the difference in \eqref{goal}, we get
\begin{align*}
 \mathcal D
  &\ge 5H(X)+6H(G\mid X,Y)-3H(G\mid Z)\\
  &\hspace{12mm}+\sum_k\E\!\left[J\bigl(W(t,q)-3H(\nu)\bigr)\right].
\end{align*}
For the label entropy given $X,Y$ use the rule once on each pair. For $H(G\mid Z)$ use the upper bound
$\sum_k\E[J(-\log\lambda_{G_k})]$, by comparison with independent
labels of law $\lambda$ on the coordinates in $Z$. At a non-dummy
outcome $(a,b,g)$ the resulting lower bound contributes
\[
 3\log R^A_a+3\log R^B_b
       -3\log\bigl(\lambda_g R^A_g(a)R^B_g(b)\bigr).
\]
For example, the mean of $J\log R^A_a$ is
$\E\sum_d P_d\log R_d$ by conditioning on the first pair's own
history. The same holds for the second pair. This step uses the
unconditional law of each pair, so it does not assume independence of
its two arms given the full past.

Let $\nu^0(a,b,g)=\lambda_g R_g^A(a)R_g^B(b)$.
Any outcome of positive conditional mass has positive reference mass
by the label rule. The remaining logarithm combines with $-3H(\nu)$
to give $3D(\nu\Vert\nu^0)\ge3D(q\Vert\rho)$ by the log-sum
inequality. Finally $H(X)=\sum_k e_k$ by the chain rule.
\end{proof}

We prove $\del_k>0$ whenever $e>0$ and $m\ge3/5$.
If $e=0$, both states are determined by the pair histories. Taking
$R_0=R_1$ equal to the point mass at the known state when $J=1$
gives $\del_k=0$.

\section{A supporting plane}\label{sec:plane}

We can bound the last term in \eqref{score} uniformly over $z$ and
$q$ using one tangent plane. The coefficients are rational functions
of four positive parameters.

\begin{lemma}\label{plane}
Choose $r_1,\ldots,r_4>0$. Define
\[
 T=\frac1{\prod_i(1+r_i)-1},\qquad
 \xi_i=T r_i\ (i\le4),\qquad \xi_5=1-\sum_{i\le4}\xi_i.
\]
Set
\begin{equation}\label{tangent}
 C=\frac{1+T}{\prod_{i=1}^4(1-\xi_i)},\quad
 C_i=C \xi_i^3\frac{1-\xi_i}{T+\xi_i}\ (i\le4),\qquad C_5=C \xi_5^3 .
\end{equation}
If $C_i\ge \exp(d)\rho_i^3$ for all five classes, then
\[
                 W(t,q)+3D(q\Vert\rho)\ge d
\]
for every $t\ge0$ and probability vector $q$.
\end{lemma}

\begin{proof}
We show that $F(q)=\min_{t\ge0}W(t,q)-3H(q)$ is convex in the
interior of the simplex. Its unique minimizing $t$ satisfies
\begin{equation}\label{root}
           \prod_{i=1}^4 (1+q_i/t)=1+1/t .
\end{equation}
Indeed $W_t$ is the logarithm of the right side divided by the left.
After subtracting one and multiplying by $t$, the left side decreases
strictly from infinity to $\sum_{i=1}^4 q_i<1$. Since the right side after these operations is one, a unique
crossing occurs. The expansion of the product defining $T$ shows
that $\xi_5>0$, and $T$ minimizes at $\xi$.

Use $q_1,\ldots,q_4$ as free coordinates. Write
\[
 M=\diag(1/q_i)+\frac{\mathbf1\mathbf1^{\mathsf T}}{q_5},
 \quad a_i=\frac1{t+q_i},\quad p_i=q_i a_i,
 \quad b=\frac1t\left(\sum_{i=1}^4p_i-\frac1{1+t}\right).
\]
Here $M$ is the Hessian of $-H$. At the minimum $W_{tt}=b>0$
and $W_{tq_i}=-a_i$. Differentiating $W_t=0$ gives
\begin{equation}\label{hess}
 \nabla^2 F=3M-\diag\left(\frac1{1-q_i}+\frac1{t+q_i}\right)
                    -\frac{aa^{\mathsf T}}b .
\end{equation}

Each of the two diagonal terms is bounded above by $M$ in quadratic
form order. For the first, if $\sum_{i=1}^5 d_i=0$ then
$\sum_i d_i^2/(1-q_i)\le\sum_i d_i^2/q_i$. This is termwise when
all $q_i\le1/2$. If $q_j>1/2$, use
\[
 \frac{d_j^2}{1-q_j}\le\sum_{i\ne j}\frac{d_i^2}{q_i},
 \qquad \frac1{1-q_i}\le\frac{1-q_j}{q_j q_i}\quad(i\ne j)
\]
and multiply the first inequality by $(2q_j-1)/q_j$.
The second diagonal bound is immediate.

For the last term in \eqref{hess} we need $a^{\mathsf T}M^{-1}a\le b$.
Indeed,
$(a^{\mathsf T}d)^2\le (a^{\mathsf T}M^{-1}a)(d^{\mathsf T}Md)$.
Now $M^{-1}=\diag(q_i)-(q_iq_j)_{i,j\le4}$, so
\[
 a^{\mathsf T}M^{-1}a
 =\frac{1}{t}\sum_{i=1}^4p_i(1-p_i)-\left(\sum_{i=1}^4p_i\right)^2.
\]
The required inequality becomes
\[
              \sum_i p_i^2+t\left(\sum_i p_i\right)^2\ge\frac1{1+t}.
\]
Let $N$ count successes in four independent trials of probabilities
$p_i$. By \eqref{root}, $\Prob(N=0)=\prod_i(1-p_i)=t/(1+t)$.
Since both the first and second moments of $N$ are multiplied by
$1+t$ upon conditioning on $N>0$, the last inequality is equivalent to
\[
             \operatorname{Var}(N\mid N>0)\le\E(N-1\mid N>0).
\]
To check it, write $b_j$ for the elementary symmetric functions of
$q_i/t$. The probabilities for $N=1,2,3,4$ are proportional to
$b_1,b_2,b_3,b_4$. We need
\[
 (b_2+2b_3+3b_4)^2\ge(2b_3+6b_4)(b_1+b_2+b_3+b_4).
\]
The difference is
\[
 (b_2^2-2b_1 b_3)+2(b_2 b_3-3b_1 b_4)
              +2b_3^2+4b_3 b_4+3b_4^2 .
\]
For $x_i=q_i/t$, the first parenthesis is
$\sum_{i<j}x_i^2x_j^2-2b_4\ge0$ by AM--GM. The second is
nonnegative by expanding the product. This proves convexity.

The tangent plane to $F$ at the trial vector is
$\sum_i q_i\log C_i$. Indeed, with $g(x)=x\log x$ we have
\[
 W(t,q)=g(1+t)+3g(t)-\sum_{i=1}^4\bigl(g(t+q_i)+g(1-q_i)\bigr).
\]
At $(T,\xi)$ the derivative of $F$ with respect to $q_i$, $i\le4$,
is $\log((1-\xi_i)/(T+\xi_i))+3\log(\xi_i/\xi_5)$. Subtracting
the scalar product of this gradient with $(\xi_1,\ldots,\xi_4)$
from $F(\xi)$ gives $\log C_5$ by \eqref{root}. This yields
\eqref{tangent}. Hence $W(t,q)-3H(q)\ge\sum_i q_i\log C_i$.
For each fixed finite $t$ this extends to the boundary by continuity.
Subtracting $3\sum q_i\log\rho_i$ proves the lemma, with the usual
convention for infinite divergence.
\end{proof}

\section{Small conditional entropy}\label{sec:small}

Suppose $0<e\le1/5000$. Use $R_0=R_1=P/(1-xy)$ when $xy<1$.
At $xy=1$ the choice is immaterial. Put
\[
 u=\E h(xy),\quad S=\frac{x+y-2xy}{1-xy},\quad
 f(s)=s\sqrt{1-s^2},\qquad B=\E x\sqrt{1-x},
\]
with $S=0$ at $xy=1$. Thus $S$ is the chance of a split, meaning
state $1$ or $2$, given the two histories and $J=1$.

\begin{lemma}\label{low}
With this rule $\del_k>0$ if $m\ge3/5$.
\end{lemma}
\begin{proof}
Splitting the entropy of the two current bits according to $J$ gives
\[
 (1-xy)H(P/(1-xy))=h(x)+h(y)-h(xy).
\]
Its mean is $2e-u$. Thus the first two terms in \eqref{score} sum to $6u-7e$. We first show
\begin{equation}\label{lowestimate}
 \del_k\ge 6u-7e+\frac5{2(1-m^2)}
                   \bigl(\E(1-xy)f(S)\bigr)^2 .
\end{equation}
Put $w=\sum_{i=1}^4 q_i$. For fixed $w$ the sum
$\sum h(z+(1-z)q_i)$ is minimized when all of $w$ is in one entry,
by concavity. Thus $W(t,q)\ge h(w)$, using
$h(z+(1-z)w)\ge(1-z)h(w)$. Group the first four classes in
$D(q\Vert\rho)$ and let $d$ denote binary divergence.
For $a=S^A S^B$, $v=a(1-a)$, this gives
\begin{align*}
 W(t,q)+3D(q\Vert\rho)
   &\ge h(w)+3d(w\Vert a)\\
   &\ge -2\log\bigl(a^{3/2}+(1-a)^{3/2}\bigr)\\
   &=-\log(1-3v+2v^{3/2})\ge\tfrac52 v .
\end{align*}
The second step follows by subtracting twice the divergence from
$w$ to the normalized powers $a^{3/2},(1-a)^{3/2}$. For the last,
use $-\log(1-r)\ge r+r^2/2$ with $r=3v-2v^{3/2}\ge2v$ and
$3-2\sqrt v+2v\ge5/2$. Now $v\ge f(S^A)f(S^B)$ since
$(1-ab)^2\ge(1-a^2)(1-b^2)$. By \eqref{psd} and Cauchy--Schwarz,
\[
 \E\bigl[Jf(S^A)f(S^B)\bigr]\ge
      \frac{(\E[Jf(S^A)])^2}{\Prob(J=1)}
      =\frac{\bigl(\E(1-xy)f(S)\bigr)^2}{1-m^2}.
\]
Here $e>0$ implies $m<1$. This proves \eqref{lowestimate}.

With $a_+=\max(a,0)$ we next prove three estimates.
\begin{align}
 u&\ge 2me-2(\log 2)B^2,\label{gram}\\
 B^2&\le me/11,\label{sq}\\
 \E(1-xy)f(S)&\ge 2(1-m-e/2)_+(\sqrt2 B-e/4)_+ .\label{split}
\end{align}
To prove \eqref{gram}, expand the logarithm as in \cite[Appendix B]{Y},
\[
 xh(y)+yh(x)-h(xy)=xy\sum_{j\ge1}
            \frac{(1-x^j)(1-y^j)}{j(j+1)}.
\]
Cauchy--Schwarz reduces the upper bound to the diagonal. The diagonal
sum without $x^2$ is $\int_x^1\int_x^1 K(ab)\,da\,db$, where
$K(z)=\sum_{j\ge1} j z^{j-1}/(j+1)$. Since
\[
 (1-z)K(z)=\tfrac12+\sum_{j\ge1}\frac{z^j}{(j+1)(j+2)}
                    \le\tfrac12(1+\sqrt z),
\]
we have $K(ab)\le1/[2(1-\sqrt{ab})]\le1/(2-a-b)$.
Integrating gives $2(1-x)\log2$. Thus the kernel on the left
is at most $2(\log2)xy\sqrt{(1-x)(1-y)}$, proving \eqref{gram}.

Under the probability measure $x\,d\Law(Q)(x)/m$, the variable
$Y_0=\sqrt{1-x}$ has mean $b=B/m$. By $h(x)\ge x(1-x)$,
$b\le\sqrt{e/m}<1/50$. Moreover
$h(x)\ge x(1-x)(1-\log(1-x))$. The function
$g(t)=t^2(1-2\log t)$ lies above its tangent at $b$ on $[0,1]$.
It is convex up to $\exp(-1)$ and concave thereafter, and the
line tangent at $b$ takes the value $g(b)+(1-b)g'(b)<1$ at $1$. Hence $e/m\ge b^2(1-2\log b)$.
First $1-2\log b>8$, giving $b<1/150$. Then
$1-2\log b>11$, proving \eqref{sq}.

Finally $S\ge x$ for $xy<1$ and $1-S=(1-x)(1-y)/(1-xy)$.
It follows that $\sqrt{1-S^2}\ge\sqrt{1-x^2}\sqrt{1-y}$.
Expanding $(1-xy)S=x(1-y)+y(1-x)$ gives
\[
  \E(1-xy)f(S)\ge 2\E(1-y)^{3/2}\,\E x\sqrt{1-x^2}.
\]
Use $(1-y)-(1-y)^{3/2}\le y(1-y)\le h(y)/2$ and
$\sqrt2-\sqrt{1+x}\le(1-x)/2$ to get \eqref{split}.

Substitute in \eqref{lowestimate} and set $a=B/\sqrt e$. Using
$12\log 2<25/3$ we obtain
\[
 \frac{\del_k}{e}\ge 12m-7-\frac{25}3 a^2+
     10\frac{(1-m-0.0001)_+^2}{1-m^2}(\sqrt2 a-0.004)_+^2 .
\]
The fraction is at most $1/4$, so the expression decreases with $a$.
At $a=\sqrt{m/11}$ the last positive part exceeds $0.326$. The
resulting lower bound
\[
     (12-25/33)m-7+10\,\frac{0.9998-m}{1+m}(0.326)^2
\]
is increasing and positive at $m=3/5$.
\end{proof}

\section{Two finite tests}\label{sec:tests}

For $e\ge1/5000$ we use the records in \texttt{tables.json}.
This section specifies the finite inequalities and explains how
they complete the proof. All decimals here and above are rational.

\subsection*{Records and rectangles}
Each interval $[\ell,r]$ for $e$ comes with a grid on $[0,1]$.
The grid defines rectangles for $(x,y)$. Put the forecast from
the later grid interval first, retaining the original order in a tie.
On grid boundaries make a fixed choice. This reordering depends only
on the pair history. For either pair it just permutes its two split
states and the four associated output classes. It preserves the
entropy sum. Each unordered pair of grid intervals selects a record
\[
      C=(s,a,u,g,v),\quad 0<s,a<1,\quad 0\le u\le\min(s/2,2-2s),
\]
where $g$ is real and $v$ is a real vector. For this record take
\[
 R_j=(s_j a,s_j(1-a),1-s_j),\qquad
 s_0=s+u/2,\qquad s_1=s-2u .
\]
Thus $R=(sa,s(1-a),1-s)$. For two records $C,C'$ the first four
entries of $\rho$ are the products of the entries of $(a,1-a)$
and $(a',1-a')$, multiplied by $ss'+uu'$. Indeed,
$\sum_j\lambda_j s_js'_j=ss'+uu'$.
Interchanging the records transposes the first four classes and
leaves the fifth unchanged. This permutation preserves both $W$
and the divergence, so checking one ordering of the two records
suffices.

\emph{Pair test.} For every pair of records, including identical
records, check the hypothesis of Lemma~\ref{plane} with
\[
              d=\tfrac12(g+g')+\langle v,v'\rangle .
\]

\emph{Corner test.} There are three nonnegative continuous functions
$K,L,M$, affine on each grid interval, with $L\le5/2$. Write
\[
  I(x,y)=(x-3/5)K(y)+(h(x)-\ell)L(y)+(r-h(x))M(y).
\]
For the selected record, at all four corners of its rectangle check
\begin{equation}\label{corners}
 \tfrac52(h(x)+h(y))+6\sum_d P_d\log R_d+(1-xy)g
           > I(x,y)+I(y,x)+10^{-8}.
\end{equation}
The difference is concave in each variable separately. For example,
the coefficient of $h(x)$ is $5/2-L(y)+M(y)\ge0$ and the other
terms are affine in $x$. Thus the test covers the whole rectangle.

\subsection*{From the tests to the theorem}
\begin{proof}[Proof of Theorem~\ref{thm} assuming the tests]
Use the pair test in \eqref{score} and apply \eqref{psd}. Since
$\E Jg^A=\E(1-xy)g$ and likewise for $B$, the left side of
\eqref{corners} averaged over the original histories bounds
$\del_k$ below. The sum $I(x,y)+I(y,x)$ is invariant under the
reordering. In the original order independence gives
\[
 \E I(x,y)=(m-3/5)\E K(y)+(e-\ell)\E L(y)+(r-e)\E M(y)\ge0 .
\]
It follows that $\del_k>0$. Together with Lemma~\ref{low} and
the case $e=0$, this proves \eqref{goal}, since some $e_k>0$.
\end{proof}

\section{Verification of the certificate}\label{sec:check}

\begin{proposition}\label{comp}
The two tests in Section~\ref{sec:tests} hold on every interval
in Table~\ref{tab}.
\end{proposition}

\begin{table}[ht]
\centering
\caption{The complete interval cover. The endpoints are in units of
$10^{-6}$. There are $n$ grid intervals, $m$ records and $d_v$
components in each vector. The last column gives a lower bound
for the smallest corner difference in units of $10^{-9}$, before
subtracting $10^{-8}$.}
\label{tab}
\small
\begin{tabular}{@{}rrrrrrrr@{}}
\toprule
$10^6\ell$&$10^6 r$&$n$&$m$&$d_v$&Corners&Pairs&Margin\\
\midrule
$200$&$800$&$76$&$100$&$1$&$11\,704$&$5\,050$&$262$\\
$800$&$2\,700$&$70$&$103$&$1$&$9\,940$&$5\,356$&$434$\\
$2\,700$&$8\,000$&$64$&$123$&$1$&$8\,320$&$7\,626$&$1\,313$\\
$8\,000$&$20\,000$&$59$&$127$&$1$&$7\,080$&$8\,128$&$5\,331$\\
$20\,000$&$44\,000$&$54$&$131$&$1$&$5\,940$&$8\,646$&$935$\\
$44\,000$&$85\,000$&$51$&$119$&$1$&$5\,304$&$7\,140$&$3\,698$\\
$85\,000$&$155\,000$&$48$&$104$&$1$&$4\,704$&$5\,460$&$45\,460$\\
$155\,000$&$260\,000$&$45$&$109$&$1$&$4\,140$&$5\,995$&$34\,986$\\
$260\,000$&$350\,000$&$42$&$85$&$1$&$3\,612$&$3\,655$&$101\,109$\\
$350\,000$&$440\,000$&$50$&$80$&$3$&$5\,100$&$3\,240$&$4\,108$\\
$440\,000$&$555\,000$&$50$&$81$&$2$&$5\,100$&$3\,321$&$87\,930$\\
$555\,000$&$700\,000$&$50$&$59$&$0$&$5\,100$&$1\,770$&$99\,372$\\
\midrule
\multicolumn{5}{l}{Total}&$76\,044$&$65\,387$&\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Computer-assisted proof]
The certificate is the integer data in \texttt{tables.json}. The
verifier in Appendix~\ref{app:check} tests both inequalities with
integers and rational numbers. We describe its inputs and the
direction of every rounding operation.

\subsection*{Input and coverage}
The initial left endpoint is $1/5000$. In each entry,
\texttt{end} gives the right endpoint in units of $10^{-6}$.
It becomes the next left endpoint. The last endpoint is $0.7>\log2$.
Use $M_0=10^{16}$ as the common denominator for the entries in
the following three arrays.
\begin{itemize}
\item \texttt{nodes} gives the grid $0=x_0<\cdots<x_n=1$.
\item \texttt{columns} gives the triples $(K,L,M)$ at its nodes.
\item \texttt{records} gives the rows $(s,a,u,g,v_1,\ldots,v_{d_v})$.
An empty vector has zero inner product.
\end{itemize}
The array \texttt{indices} lists zero-based record numbers, one
for each $(i,j)$ in lexicographic order with $0\le i\le j<n$.
The first forecast lies in interval $j$ and the second in interval
$i$. The verifier checks the lengths, ordering and parameter ranges,
including $2L\le5$ at each grid node.

\subsection*{Corner differences}
All logarithm arguments used for nonzero terms lie in $(0,1]$.
Reduce the argument to $x=2^{-k}t$ with $1\le t\le2$, $k\ge0$,
and put $v=(t-1)/(t+1)$. The positive series for the logarithm
gives
\[
 0\le \log t-2\sum_{j=0}^{19}\frac{v^{2j+1}}{2j+1}
    \le \frac{2v^{41}}{41(1-v^2)}\le\frac{3\cdot 3^{-41}}{40}.
\]
Enclose $\log x=\log t-k\log2$ by interval subtraction.
Round the lower endpoint down and the upper endpoint up in units
of $10^{-25}$. Write $\ell_-(x),\ell_+(x)$ for these two bounds.
In the term $6\sum P_d\log R_d$ use $\ell_-(R_d)$. In every
occurrence of $h(x)$ use
\[
             -x\ell_+(x)-(1-x)\ell_+(1-x)
\]
with zero terms omitted. The upper logarithm bounds give a lower
entropy bound because both multipliers are nonpositive.
The nonnegative coefficients in \eqref{corners} ensure that the
result is a lower bound for each corner difference.

\subsection*{The five class inequalities}
For a pair of records the verifier forms integers
$p_i=M_0^4\rho_i$ and $c=M_0^2 d$. For instance, the probability of
two split states is $ss'+uu'$, and the four corresponding class
probabilities have two additional factors from $a,1-a,a',1-a'$.
All five reference masses are positive in the table.

Trial points have the form $r_i=X_i/J$, with $X_i,J$ positive
integers. Set
\[
 R_*=J^4,\quad D_0=\prod_{i=1}^4(J+X_i)-R_*,
 \quad Q_i'=X_i J^3,\quad H_*=\prod_{i=1}^4(D_0-Q_i').
\]
Thus $T=R_*/D_0$ and
$\xi_i=Q_i'/D_0$. Since $D_0>\sum_i Q_i'$, the fifth mass
is positive as well. The search for $X_i,J$ needs no accuracy
assumption. The program checks these integers by substitution.

For $S_0=10^{36}$ the verifier constructs an integer $E$ such that
$E/S_0\ge\exp(d)$. It first checks $d<2^{44}$. Since
$-\log(1-y)\ge y$ for $y<1$,
\[
       \exp(d)\le (1-d/2^{44})^{-2^{44}}.
\]
Round $(1-d/2^{44})^{-1}$ upward in units of $1/S_0$ and square
$44$ times, rounding upward after each square. Every quantity
being squared is positive. With $U=(D_0+R_*)M_0^{12}S_0$,
the final integer tests are
\begin{align*}
 E p_i^3 H_*(R_*+Q_i')&\le U(Q_i')^3(D_0-Q_i')\qquad(i\le4),\\
 E p_5^3 H_*&\le U\left(D_0-\sum_{i=1}^4 Q_i'\right)^3 .
\end{align*}
By \eqref{tangent} these give $C_i\ge\exp(d)\rho_i^3$ for every
class. Only the final rational trial point enters the test.

There are $2n(n+1)$ corners counted with multiplicity and
$m(m+1)/2$ unordered record pairs in each interval. The verifier
passed every test in Table~\ref{tab}.
\end{proof}

\section{Reproduction}\label{run}

The PDF includes the programs and certificate as file attachments.
Alternatively, compiling \texttt{two\_fifths.tex} with pdf\LaTeX{}
in an empty directory writes the files beside the source.
The source leaves existing copies in place. The file
\texttt{verify.log} contains the verification output.

\subsection*{Checking the theorem}
With Python 3.9 or later, keep \texttt{check.py} and
\texttt{tables.json} together and run
\begin{center}
\texttt{python3 check.py}
\end{center}
The checker requires only the Python standard library. A successful
run ends with
\begin{center}
\texttt{PASS\ \ \ 76044 corners\ \ \ 65387 pairs}
\end{center}
The program raises an error on a failed test, including failure to
find a suitable tangent. Only the verification of the finite tests
is automated. The deductions from them are given in
Sections~\ref{experiment}--\ref{sec:tests}.

\subsection*{Optional reconstruction}
For the search use NumPy and SciPy. Appendix~\ref{app:gen}
contains the fixed parameters, the optimization and the conversion
to integers. Run the following commands in a directory where
\texttt{candidate.json} does not already exist.
\begin{center}
\begin{tabular}{l}
\texttt{python3 generate.py}\\
\texttt{python3 check.py candidate.json}
\end{tabular}
\end{center}
The first program uses floating point arithmetic and linear programming.
Solver choices can change the resulting records. A newly generated
table must pass the second command on its own. These search choices
play no role in verifying the distributed table.

\subsection*{Optional arithmetic cross-check}
The optional script \texttt{audit.py} provides a
second arithmetic check. With the package \texttt{python-flint}
installed, run \texttt{python3 audit.py}.
This program constructs the reference law from the two label
probabilities and tests the logarithmic inequalities directly
with $192$-bit ball arithmetic. It shares the tangent proposal
routine with the integer verifier. It obtained positive lower
bounds for all corner and class tests. The optional package versions
used for these calculations are listed in \texttt{requirements.txt}.

\clearpage
\appendix
\section{Complete certificate verifier}\label{app:check}

The following listings reproduce \texttt{check.py} in full, with
line numbers from the file. This is the only program required to
check Proposition~\ref{comp}. The two entries returned by
\texttt{log\_bounds} are the lower and upper bounds, in that order.
The method \texttt{entropy} uses the second entry.

\subsection*{Rational bounds for logarithms and entropies}
\source{check.py}{1}{40}

\clearpage
\subsection*{Choosing a tangent}
A good trial point approximately equalizes the five quantities
$C_i/\rho_i^3$. To see the equations used by the search,
put $y_i=\xi_i/\xi_5$ for $i\le4$ and write $r_i=y_i/z$.
Equation~\eqref{root} gives
\[
 z=b_2+b_3/z+b_4/z^2,\qquad
 y_i=\frac{\rho_i}{\rho_5}
       \left(\frac{z+y_i}{1+\sum_{j\ne i}y_j}\right)^{1/3},
\]
where $b_j$ is the $j$th elementary symmetric function of the four
$y_i$. The first equation normalizes the trial vector. The second
comes from $C_i/\rho_i^3=C_5/\rho_5^3$.
The routine stores approximations to $10^{40}y_i$ and $10^{40}z$.
The integers returned give the four ratios $r_i$ to test. Whether
the iterations converge is immaterial.

\source{check.py}{41}{78}

\clearpage
\subsection*{Accepting a pair of records}
The input rows are scaled by $10^{16}$. The names \texttt{R},
\texttt{D}, \texttt{Q}, \texttt{H} and \texttt{S} in the code
represent $R_*,D_0,(Q_i'),H_*$ and $S_0$ in
Section~\ref{sec:check}. The three tests on the proposed point
check the sign, type and normalization before the program clears
denominators.

\source{check.py}{79}{107}

The first four inequalities have a factor $R_*+Q_i'$ on the left
because $T+\xi_i=(R_*+Q_i')/D_0$. The fifth class has no such
factor. The call to \texttt{zip} in the inner product is between
vectors of the same dimension, as checked in the next routine.

\clearpage
\subsection*{An entire entropy interval}
Each record index selects the same reference law at all four
corners. The proof of separate concavity in Section~\ref{sec:tests}
makes this sufficient for the interior of the rectangle.

\source{check.py}{108}{155}

\clearpage
\subsection*{Coverage and recorded output}
The program accepts a path on the command line for checking new
certificates. The default is the table beside the program.

\source{check.py}{156}{174}

The following is the complete output for the distributed certificate.
The margins are rounded down. The smallest reported value is
$262\cdot10^{-9}$, exceeding the required $10^{-8}$.

\VerbatimInput[fontsize=\codefont,frame=lines,framesep=4pt]{verify.log}

The calculation involves $5\cdot65\,387=326\,935$ class
inequalities. A single successful trial vector proves all five
simultaneously for a given pair of records. By Lemma~\ref{plane},
this covers all conditional probability vectors and all dummy
probabilities, without a discretization of either.

\clearpage
\section{Complete certificate generator}\label{app:gen}

This appendix gives \texttt{generate.py}. The twelve entropy
intervals and the search parameters are explicit. All optimization
is confined to the generation of candidate data. The program in Appendix~\ref{app:check} verifies the final table.

\subsection*{Parameters and grids}
First divide the interval of possible forecasts into $n$ parts.
The grid is denser near the ends, where derivatives of binary
entropy are large. The first nine grids also depend on the lower
entropy endpoint. Interval numbers in the program start at zero.

\source{generate.py}{1}{43}

\clearpage
\subsection*{Scores for individual reference laws}
For two records let $w=ss'+uu'$. A useful numerical score is
\[
 V(w,a,a')=\inf_{t,q}\bigl(W(t,q)+3D(q\Vert\rho)\bigr).
\]
For clarity, $\rho$ depends on $w,a,a'$ as in
Section~\ref{sec:tests}. The first routine below gives estimates
of this value and of the first four entries of a trial vector.
It solves the equations from Appendix~\ref{app:check} for many
arguments at once. At an exact solution the fifth log ratio is
$\log C_5-3\log\rho_5$.

\source{generate.py}{44}{65}

In the first nine intervals we set $u=0$. Starting with a trial
record, let $v_0$ approximate $\sqrt{V(s^2,a,a)}$ and let $b$
be the corresponding entry of \texttt{LEVEL}. We set
\[
              g=2bv_0-b^2,\qquad v=v_0-b .
\]
For two such records $(g+g')/2+vv'=v_0v_0'$.
This reduces the number of parameters in the search.
The pair test still checks every product required by the proof.

\clearpage
\subsection*{The first nine intervals}
At a rectangle midpoint, \texttt{s} is the conditional probability
of a split and \texttt{a} is the share of the first split state.
The routine tries several nearby reference laws, keeping the one
with the largest estimated local score. The last rescaling slightly
reduces the proposed products for small split probabilities.

\source{generate.py}{66}{98}

\clearpage
\subsection*{The three upper intervals and the constraint matrix}
Here the routine allows $u>0$. The expression
$0.50+0.736a(1-a)$ interpolates between the two target values
$0.50$ and $0.684$ for $s^2+u^2$. These choices are heuristics
for finding records. The function \texttt{columns} constructs the
linear constraints in the nodal values of $K,L,M$.

\source{generate.py}{99}{139}

\clearpage
\subsection*{Solving for the scalar entries}
For fixed reference probabilities and vectors $v$, the unknown
values of $g$ enter both tests linearly after taking logarithms.
The right sides for the pair constraints use estimated scores
minus the inner products. Starting with the diagonal constraints,
the routine adds violated pairs to the linear program.

\source{generate.py}{140}{178}

\clearpage
\subsection*{Reducing the number of records}
Initially there is one record for each rectangle. Several
rectangles can use the same record if it gives enough slack at
all their corners. For fixed multipliers, this amounts to covering
the rectangles by sets of eligible records.

\source{generate.py}{179}{217}

\clearpage
\subsection*{Rounding and writing the table}
The output file has a different name from the input used by
default in Appendix~\ref{app:check}. Its entries are explicitly
converted to integers before serialization.

\source{generate.py}{218}{264}

\clearpage
\section{A second arithmetic check}\label{app:cross}

The optional script \texttt{audit.py} evaluates both inequalities
directly using Arb balls. It uses the same certificate and the
tangent proposal routine from Appendix~\ref{app:check}.
This gives a second arithmetic check of the finite inequalities.
The underlying mathematical argument is the same.

\source{audit.py}{1}{47}

\clearpage
\subsection*{Class bounds and completion of the cross-check}
The masses are reconstructed by averaging over the two labels.
The midpoint operation is used only to supply input to the trial
point search. The reference masses in the final logarithms retain
their full enclosures.

\source{audit.py}{48}{80}

For the certificate in this article the output was
\begin{center}
\texttt{BALL CHECK PASSED\ \ \ 76044 corners\ \ \ 65387 pairs}
\end{center}

\inputfile{tables.json}
\ifwritedata

\fi
\embedfile[mimetype={application/json},filespec={tables.json},desc={Complete integer certificate}]{tables.json}
\end{document}